\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[margin=27mm]{geometry}
\usepackage{xcolor,tikz,booktabs,needspace}
\usetikzlibrary{matrix,fit,positioning}
\newcommand{\one}{\mathbf{1}}
\newcommand{\rank}{\operatorname{rank}}
\newcommand{\lean}[1]{\texttt{\small #1}}
\definecolor{ink}{HTML}{16476B}
\usepackage[colorlinks,allcolors=ink]{hyperref}

\newcommand{\PaperTitle}{Testing All Tensor Flattenings for Rank at Most Two with Logarithmically Many Cuts}
\newcommand{\VersionDate}{26 December 2026}
\hypersetup{pdftitle={\PaperTitle},pdfauthor={YURI ODAGIRI},pdfsubject={Preprint}}
\title{\bfseries\fontsize{18.5}{22}\selectfont
Testing All Tensor Flattenings for Rank\\
at Most Two with Logarithmically Many Cuts}
\author{\href{https://orcid.org/0009-0001-2250-1784}{YURI ODAGIRI}}
\date{Preprint v1.0.0 \enspace$\cdot$\enspace \VersionDate%
\enspace$\cdot$\enspace\href{https://doi.org/10.5281/zenodo.25648240}{doi:10.5281/zenodo.25648240}%
\enspace$\cdot$\enspace\href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}

\allowdisplaybreaks[1]

\begin{document}
\maketitle
\vspace{-1em}
\begin{abstract}
For a tensor with $d\ge4$ axes, which flattenings must we test to
ensure that every flattening has matrix rank at most two?
Over any field, with all dimensions at least two, we characterize
every universal list of tests. On each set of four axes, the list
must induce at least two of the three balanced splits. For each
triple it must separate any axis of dimension at least three from
the other two. The proof combines cuts that cross on the axes
whose single-axis ranks are at least two.

The minimum number of tests is $\Theta(\log d)$ uniformly in
the field and dimensions. With $m=\lceil\log_2 d\rceil$, a greedy
choice of binary linear forms gives $5m-2$ tests, and at least
$m+\lceil\log_2(d-2)\rceil-1$ are necessary. We determine the
minimum for every choice of dimensions through eight axes.
At 64 axes the minimum is fifteen among $2^{63}-1$ nontrivial cuts. One list of fifteen works for all fields and dimensions
at each $4\le d\le64$, and none works at 65 axes. The four-axis
condition alone forces this upper limit of 64 rows on the binary
array of fifteen cuts. The minimum distance of six required at
65 rows would by itself allow 128. We formalize the proofs in Lean~4.
\end{abstract}

\section{Which flattenings must we test?}\label{sec:intro}

A tensor with 64 axes of dimensions at least two has $2^{63}-1=9{,}223{,}372{,}036{,}854{,}775{,}807$
nontrivial cuts up to reversal. To check whether every corresponding
matrix has rank at most two, we can choose fifteen cuts before
seeing the tensor. Fourteen never suffice. Which cuts work, and
how does the minimum grow with the number of axes?

Fix a field $K$ and a set $I$ of $d\ge4$ axes of dimensions $n_i\ge2$.
A cut $c:I\to\{0,1\}$ specifies a matrix flattening, with the indices
on side one for its rows and the remaining indices for its columns.
Up to reversal, a cut is uniquely determined by the set of axes on
the side away from a fixed axis. All subsets of the other $d-1$ axes
occur, giving $2^{d-1}-1$ nonconstant cuts. Our cost counts matrices
tested. Each flattening rearranges the same tensor entries, but the
matrix shapes can vary widely. This count makes no prediction about
the running time of a rank algorithm.

Four axes are the first case with a cut having at least two axes on
each side. With two or three axes every nonconstant cut isolates a
single axis, up to reversal. We give the exact criteria for those
cases in Section~\ref{sec:tensors}.

Call a list of cuts \emph{universal} if, for every tensor of these
dimensions over $K$, a rank bound of two on the listed flattenings
forces the same bound on all flattenings. The same lists work
for testing every pairwise difference in an arbitrary set of tensors
(Lemma~\ref{lem:flat}). Each test measures matrix rank.

Let $H$ index our $k$ tests. Record the cuts as columns of a
binary array, with a row $x_i\in\{0,1\}^H$ for each axis. Write
\begin{equation}\label{eq:diff}
 D_{ij}=\{a\in H:x_i(a)\ne x_j(a)\},\qquad
 d_{ij}=|D_{ij}|.
\end{equation}
Lists may contain repeated or constant columns. When minimizing the
length we count only nonconstant columns, since constant cuts always
have rank at most one. We use two conditions on the rows.
\begin{align}
 D_{ij}\cap D_{rs}\ne\varnothing
   &\quad\text{for distinct }i,j,r,s, \tag{W}\label{eq:W}\\
 D_{ij}\cap D_{ir}\ne\varnothing
   &\quad\text{for distinct }i,j,r\text{ with }n_i\ge3. \tag{T}\label{eq:T}
\end{align}

\begin{theorem}[Universal tests]\label{thm:tensor}
Over any field, for $d\ge4$ and all $n_i\ge2$, a list is universal
if and only if it satisfies \eqref{eq:W} and \eqref{eq:T}.
A list is also universal if and only if each tensor in the two
families of Section~\ref{sec:tensors} has rank greater than two
on some listed cut.
\end{theorem}

The cut in either condition must separate the members \emph{within}
both pairs. On four axes \eqref{eq:W} asks for two distinct balanced
splits, as in Figure~\ref{fig:cuts}. Indeed, a cut splits both $(i,j)$
and $(r,s)$ exactly when it induces $ir\mid js$ or $is\mid jr$.
K\"orner and Simonyi \cite[p.~357, proof of Theorem~1]{KS}
use the following equivalence.

\begin{lemma}\label{lem:quartets}
Condition~\eqref{eq:W} holds exactly when the list induces at least
two of the three $2\mid2$ splits on every four axes. In particular
a universal list contains two crossing cuts, with all four pairs of
bits present on their two columns.
\end{lemma}
\begin{proof}
Each pairing requires one of the two splits other than its own.
This holds for all three pairings exactly when at least two splits
occur. Any two different balanced splits realize all four bit pairs.
\end{proof}

\begin{figure}[htb]
\centering
\begin{tikzpicture}[font=\small]
\matrix (M) [matrix of math nodes, nodes={minimum width=7mm,minimum height=4.7mm},
  row sep=0mm,column sep=2.5mm] {
 & a & b & c & e \\
 i&0&0&1&0\\
 j&1&0&0&0\\
 r&0&1&0&1\\
 s&0&0&1&1\\
};
\draw[ink,very thick,rounded corners=2pt]
  (M-2-4.north west) rectangle (M-5-4.south east);
\draw (M-3-1.south west) -- (M-3-5.south east |- M-3-1.south west);
\draw (M-2-1.north west) -- (M-2-5.north east);
\node[anchor=west] at (3.25,.28) {$D_{ij}=\{a,c\}$};
\node[anchor=west] at (3.25,-.67) {$D_{rs}=\{b,c\}$};
\end{tikzpicture}
\caption{An illustration for two specified pairs. Only column $c$
separates both $(i,j)$ and $(r,s)$. Columns $c$ and $e$ induce the two balanced splits
$is\mid jr$ and $ij\mid rs$, respectively.}
\label{fig:cuts}
\end{figure}

Write $g=\#\{i:n_i\ge3\}$ and $m=\lceil\log_2 d\rceil$, and denote
the minimum length of a universal list by $\tau(d,g)$.

\begin{theorem}[Logarithmic test count]\label{thm:log}
The minimum length $\tau(d,g)$ depends only on $d,g$ and is
nondecreasing in both. Uniformly over all fields and allowed dimensions,
\[
 m+\lceil\log_2(d-2)\rceil-1\ \le\ \tau(d,g)\ \le\ 5m-2 .
\]
For $g=d$ we also have $\tau(d,d)\ge2m-1$.
For each $d$ one list of length $5m-2$ works over every field for
every choice of dimensions. In particular $\tau(d,g)=\Theta(\log d)$.
\end{theorem}

Section~\ref{sec:small} gives all minima through eight axes.
The next result fixes a larger test budget and finds the largest
number of axes it can handle.

\begin{theorem}[Fifteen tests]\label{thm:count}
A universal list of length $15$ exists if and only if $d\le64$.
For each $4\le d\le64$ one such list works over every field
for all $n_i\ge2$. At $d=64$ the minimum is $15$ for every $g$,
and at $d\ge65$ at least $16$ tests are necessary.
\end{theorem}

\paragraph{From local obstructions to all cuts.}
Take a product of two diagonal tensors, one on each of two disjoint
pairs of axes. Each diagonal uses only the symbols $0,1$. In quantum
information language, these are two unnormalized Bell pairs. A cut
that splits both pairs reveals a $4\times4$ identity matrix, whereas
keeping either pair together gives rank at most two. A three-axis
tensor of rank three on the distinguished cut forces \eqref{eq:T}.

Now fix a tensor that passes a list satisfying \eqref{eq:W}.
Call an axis active if its single-axis rank is at least two.
Section~\ref{sec:active} shows that any cut separating two
active axes has rank at least two. Suppose two
cuts of rank at most two cross on the active axes, so that all
four intersections of their sides contain active axes. Each
intersection then has rank at least two as a cut.
Section~\ref{sec:cross} gives rank at most two for every union
of these blocks. With at least four active axes,
Proposition~\ref{prop:many} uses this rule to reach every cut
from \eqref{eq:W} alone. The sufficiency proof uses \eqref{eq:T}
only for tensors with at most three active axes.

\paragraph{Ordinary tensor rank over finite fields.}
Over $\mathbb F_q$, the companion preprint
\cite[Theorems~1.1 and 1.2, Corollary~6.1]{Spectrum}
determines the ordinary tensor ranks attained under the full
flattening bounds. The same spectrum holds for tensors passing
any list satisfying \eqref{eq:W} and \eqref{eq:T}, including the
fifteen-cut lists of Theorem~\ref{thm:count} for $4\le d\le64$.
The first gap occurs at $d=q+2$, where the spectrum is
$\{0,1,\ldots,q+2\}\cup\{2q+2\}$. Corollary~6.2 of \cite{Spectrum}
applies Theorem~\ref{thm:log} to preserve the spectrum for each
prescribed set of active axes with a single list over all fields.

\paragraph{Relation to secant varieties.}
For complex tensors, Landsberg and Manivel
\cite[Theorem 5.1]{LM} identify the projective locus cut out by
the $3\times3$ minors of all flattenings with the secant variety
$\sigma_2$ of the Segre product, the locus of border rank at most two.
Raicu \cite[Theorem 4.1]{Rai} treats ideal generation for
Segre--Veronese varieties in characteristic zero.
For products of complex projective lines, Micha{\l}ek, Oeding and
Zwiernik \cite[Section 6, Corollary 6.5]{MOZ} define the projective
scheme using cuts with at most three factors on one side. For $d\ge7$
these sides index distinct cuts up to reversal, since the union of
two such sides has at most six axes. The full family has
$\binom d1+\binom d2+\binom d3$ cuts, or $43{,}744$ when $d=64$.

For the underlying set, Theorem~\ref{thm:tensor} decides exactly which
lists suffice. At $d=64$ fifteen cuts give that same set. More generally
only logarithmically many cuts are needed, even for the rank test over
arbitrary fields and dimensions. Whether their minors generate the
defining ideal is a separate question.

For complex four-qubit states, Gharahi, Mancini and Ottaviani
\cite[Appendix B, Theorem 2(i)]{GMO} show that the largest balanced
rank occurs at least twice. Cadney et al.~\cite[Theorems 1, 2 and 5]{CHLW}
study product bounds on four-party ranks. Proposition~\ref{prop:cross}
propagates the bound two across crossing cuts over any field when each block has rank at least two.

\paragraph{From the criterion to short lists.}
Section~\ref{sec:log} selects binary linear forms by counting
the pairs of differences they separate. For the sharp result
at 64 axes, Section~\ref{sec:construction} gives a construction.
Sections~\ref{sec:majority}--\ref{sec:fourteen} exclude shorter lists
even under \eqref{eq:W} alone, without assuming linearity. To see where
this condition enters, Theorem~\ref{thm:distance} compares separation
with minimum distance at the same lengths.

\section{Which cuts detect the local obstructions?}\label{sec:tensors}

Keep $n_i\ge2$ and write $[n]=\{0,\ldots,n-1\}$. For $T:\prod_{i\in I}[n_i]\to K$,
the rows and columns of $M_c(T)$ index assignments on $c^{-1}(1)$
and $c^{-1}(0)$ respectively. Each entry evaluates $T$ at the combined
assignment. Put $r_c(T)=\rank M_c(T)$. A tensor passes a list if
$r_c(T)\le2$ for each listed cut $c$.

\begin{lemma}\label{lem:flat}
A list is universal if and only if, for every set of tensors,
whenever all pairwise differences pass, every such difference
has rank at most two on every cut. To compute $r_c(T)$ one may use full
assignments $u,v$ as row and column indices and evaluate $T$ at
\[
  (u*_c v)_i =
  \begin{cases}u_i&c(i)=1,\\v_i&c(i)=0.\end{cases}
\]
Reversing a cut preserves rank, and a constant cut has rank at most one.
If there are four functions $f,g,h,q$ on full assignments such that
\[
  T(u*_c v)=f(u)g(v)+h(u)q(v)\qquad\text{for all }u,v,
\]
then $r_c(T)\le2$. In particular this applies when $T=A+B$ and each
of $A(u*_c v)$ and $B(u*_c v)$ is a product of a function of $u$ and
a function of $v$.
\end{lemma}
\begin{proof}
Apply universality to each difference. Conversely, the differences of
$\{0,T\}$ are $0,T,-T$, and negation preserves rank.
Restricting full assignments to the two sides repeats rows and columns.
Extending partial indices by zeros recovers the original matrix as a
submatrix. Neither operation increases rank. Reversal transposes the
matrix, and a constant cut gives only one row or one column.
Two products give a factorization of inner dimension two.
For a function of two coordinates on the same side, take the other
factor to be one. Such products remain products under pointwise multiplication.
\end{proof}

For a coordinate assignment $u$, let $e_i^b(u)=\one_{\{u_i=b\}}$,
with values in $K$. All products of functions below are pointwise.

\begin{proposition}\label{prop:pairs}
For four distinct axes put
\[
 B_{ij}=e_i^0 e_j^0+e_i^1 e_j^1,\qquad P_{ij,rs}=B_{ij}B_{rs}.
\]
The rank $r_c(P_{ij,rs})$ exceeds two exactly when $c$ separates
both pairs. In that case it is exactly four.
\end{proposition}
\begin{proof}
If $c(i)=c(j)$, the first factor is a single product as in
Lemma~\ref{lem:flat}. Expand the second factor in its two terms.
This gives the required upper bound, and the same argument works if
$c(r)=c(s)$. If both pairs are separated, use the same four full
assignments $R(b,b')$, $(b,b')\in\{0,1\}^2$, for rows and columns
of the padded matrix. Set $R(b,b')$ equal to $b$ on $i,j$ and
to $b'$ on every other axis. The selected entry is one precisely
when the two bit pairs agree and zero otherwise. This gives the
identity of order four. Conversely, expanding both factors gives
four separated products. Stacking their first factors as columns
and their second factors as rows gives a matrix factorization of
inner dimension four.
\end{proof}

\begin{proposition}\label{prop:triple}
Let $i,j,r$ be distinct with $n_i\ge3$. Define
\[
 Q_{i;jr}=B_{ij}e_r^0+e_i^2 e_j^0 e_r^1.
\]
Then $r_c(Q_{i;jr})>2$ exactly when $c$ separates $i$ from both $j$
and $r$. In this case the rank is three.
\end{proposition}
\begin{proof}
When $i,j$ are on the same side, the displayed expression gives two
products. When $i,r$ are on the same side, use
\[
 Q_{i;jr}=(e_i^0e_r^0+e_i^2e_r^1)e_j^0+e_i^1e_r^0e_j^1 .
\]
Otherwise, for $t=0,1,2$, use the full assignment with value $t$ at
$i$, $\one_{\{t=1\}}$ at $j$ and $\one_{\{t=2\}}$ at every other axis.
Here $t$ is a coordinate index. Using these three assignments for
both rows and columns of the padded matrix gives the identity of
order three in either orientation. Expanding $B_{ij}$ shows that
three products suffice.
\end{proof}

\paragraph{Two or three axes.}\label{par:tiny}
With three axes, condition~\eqref{eq:T} characterizes universality.
Proposition~\ref{prop:triple} gives necessity. Conversely every
nonconstant cut has a singleton side. Its rank is at most that axis
dimension by the row count, and \eqref{eq:T} supplies the cut up to
reversal whenever that dimension is at least three. With two axes
there is only one nonconstant cut up to reversal. It needs testing
exactly when both dimensions are at least three, since then a matrix
can contain an identity block of order three.

\begin{theorem}\label{thm:witness}
The selected cuts detect every $P_{ij,rs}$ and $Q_{i;jr}$ above, in the
sense of producing rank greater than two on at least one selected cut
for each tensor, if and only if \eqref{eq:W} and \eqref{eq:T} hold.
This criterion is necessary for the implication of
Theorem~\ref{thm:tensor}.
\end{theorem}
\begin{proof}
The two propositions give the equivalence. Each indicated separation
can be realized by some cut, so any witness missed by the list violates
the single-tensor implication.
\end{proof}

The detecting cut may depend on the witness. The implications are
\[
 \text{universal test of Theorem~\ref{thm:tensor}}
 \quad\Longrightarrow\quad
 \text{all witnesses detected}
 \quad\Longleftrightarrow\quad
 \eqref{eq:W}\text{ and }\eqref{eq:T}.
\]
For $d\ge4$ we will reverse the first arrow in Section~\ref{sec:generate}.

\begin{lemma}\label{lem:bound}
Suppose that \eqref{eq:W} holds. For any pair $i\ne j$, projection to
$D_{ij}$ is injective on the other $d-2$ rows. If $d\ge4$, all full
rows are distinct. Under \eqref{eq:T} one can include each endpoint of
dimension at least three in the projection, for $d\ge4$.
If any two pairs, even overlapping ones, are separated by some
common test, one can include both endpoints.
\end{lemma}
\begin{proof}
We apply the projection argument of
K\"orner and Simonyi \cite[p.~357]{KS} to any fixed pair $i,j$.
Equality of projections onto $D_{ij}$ of two other rows would contradict \eqref{eq:W}.
For $d\ge4$ use two other points to see that $D_{ij}$ is nonempty.
Condition~\eqref{eq:T} distinguishes $i$ from each other row on
$D_{ij}$ when $n_i\ge3$, and likewise for $j$. The two endpoints differ
there. Allowing overlapping pairs gives the last assertion directly.
Thus the number of rows retained cannot exceed $2^{d_{ij}}$.
\end{proof}

Thus, for every universal list, writing $\epsilon_i=\one_{\{n_i\ge3\}}$,
we obtain
\begin{equation}\label{eq:distance}
 2^{d_{ij}}\ge d-2+\epsilon_i+\epsilon_j\qquad (i\ne j).
\end{equation}

\section{Which axes can affect a rank?}\label{sec:active}

We return to the sufficiency question in Theorem~\ref{thm:tensor}.
Keep $n_i\ge2$ and fix a tensor $T$. Identify each cut with its
side $S\subseteq I$ labelled one. Write $r_S=r_S(T)$ and let
$L_S$ denote the square matrix with entries $T(x*_S y)$ as in
Lemma~\ref{lem:flat}. We call $i$ \emph{active} if $r_{\{i\}}\ge2$.

\begin{lemma}\label{lem:split}
If $r_S\le1$, then for every $E\subseteq I$,
\begin{equation}\label{eq:split}
 r_E=r_{E\cap S}\,r_{E\setminus S}.
\end{equation}
\end{lemma}
\begin{proof}
The zero tensor is immediate. Otherwise every flattening has
positive rank, by any nonzero entry, so $r_\varnothing=1$.
The minor of $L_S$ on rows and columns $x,y$ gives
\begin{equation}\label{eq:swap}
 T(x)T(y)=T(x*_S y)T(y*_S x).
\end{equation}
In particular if $T(z)\ne0$, then
$T(x*_S y)=T(x*_S z)T(z*_S y)/T(z)$, a product in the two
indices. Conversely any such product has rank at most one.

To compare ranks without changing the index sets, permute pairs of
full assignments by the involution
$\pi(x,y)=(x*_S y,y*_S x)$. We obtain
\[
 (L_{E\cap S}\otimes L_{E\setminus S})_{(x,y),(w,t)}
 =
 (L_E\otimes L_\varnothing)_{\pi(x,y),\pi(w,t)} .
\]
Indeed, apply \eqref{eq:swap} to $x*_{E\cap S}w$ and
$y*_{E\setminus S}t$. Taking ranks proves \eqref{eq:split}.
Here the rank of a Kronecker product of square matrices is the
product of their ranks. Reduce each matrix to diagonal form by
invertible left and right multipliers. The corresponding Kronecker
multipliers are invertible by the determinant formula, and the
nonzero diagonal entries of the product are indexed by pairs
of nonzero diagonal entries.
\end{proof}

Deleting an inactive axis from a cut preserves rank. Indeed, take
$S$ to be that singleton in \eqref{eq:split}. For $T\ne0$ the first
factor is one, and for $T=0$ all ranks are zero. Thus the rank of
a cut depends only on its restriction to the active axes.

\begin{lemma}\label{lem:active}
Suppose $T$ passes a list satisfying \eqref{eq:W}. Every cut that
separates two active axes has rank at least two.
\end{lemma}
\begin{proof}
Call two axes linked if no cut of rank at most one separates them.
Every active axis $i$ has a distinct linked partner. Indeed, the
presence of an active axis implies $T\ne0$. Cuts of rank at most
one are closed under reversal and intersection, the latter by
\eqref{eq:split} and positivity. If no partner existed, we could
exclude each other axis by such a cut containing $i$. Intersecting
these cuts, starting with $I$, would isolate $i$ with rank at
most one.

Suppose $r_S\le1$ with active axes $i\in S$ and $j\notin S$.
Choose partners $u$ of $i$ and $v$ of $j$. Then $u\in S$ and
$v\notin S$, so \eqref{eq:W} gives a test $E$ separating both
pairs. Now $E\cap S$ separates $i,u$ and $E\setminus S$ separates
$j,v$. Both ranks are at least two by linkage, giving $r_E\ge4$
by \eqref{eq:split}, a contradiction.
\end{proof}

\begin{lemma}\label{lem:few}
Suppose $T$ passes a list with distinct binary labels satisfying
\eqref{eq:T}. If at most three axes are active, every cut has
rank at most two.
\end{lemma}
\begin{proof}
On the active axes, up to reversal a cut is constant or isolates
one axis $i$. A constant restriction gives rank at most one.
The singleton rank is at most $n_i$ by the row count. If $n_i\ge3$
and two other axes are active, \eqref{eq:T} gives a test isolating
$i$ among the three. If just one other axis is active, the two
binary labels are distinct, again giving the required test.
The rank agrees with that of the test by reversal and deletion of
inactive axes.
\end{proof}

\section{Combining two cuts}\label{sec:cross}

Let $S,E$ be cuts and write $A=S\setminus E$, $B=S\cap E$,
$C=E\setminus S$ and $D=I\setminus(S\cup E)$. Abbreviate unions
by concatenation. We will use the following implication, illustrated
in Figure~\ref{fig:cross}.

\begin{proposition}\label{prop:cross}
Suppose $r_{AB},r_{BC}\le2$ and $r_A,r_B,r_C,r_D\ge2$. Then
every cut given by a union of the four blocks has rank at most two.
\end{proposition}

\begin{figure}[htb]
\centering
\begin{tikzpicture}[x=8mm,y=7mm,font=\small]
\foreach \x/\t in {0/{AB},5/{BC},10/{AC}}{
  \begin{scope}[shift={(\x,0)}]
    \ifnum\x=0 \fill[ink!20] (0,1) rectangle (3,2);\fi
    \ifnum\x=5 \fill[ink!20] (1.5,0) rectangle (3,2);\fi
    \ifnum\x=10
      \fill[ink!20] (0,1) rectangle (1.5,2);
      \fill[ink!20] (1.5,0) rectangle (3,1);
    \fi
    \draw (0,0) rectangle (3,2) (1.5,0) -- (1.5,2) (0,1) -- (3,1);
    \node at (.75,1.5) {$A$}; \node at (2.25,1.5) {$B$};
    \node at (.75,.5) {$D$}; \node at (2.25,.5) {$C$};
    \node at (1.5,-.55) {$r_{\t}\le2$};
  \end{scope}
}
\node at (4,1) {and};
\node at (9,1) {$\Longrightarrow$};
\end{tikzpicture}
\caption{The four blocks, with the row side of each cut shaded.
Assuming the four individual block ranks are at least two, the
two cuts on the left control the diagonal pair on the right and
each individual block.}
\label{fig:cross}
\end{figure}

Work first with an array $F(a,b,c,e)$ over a common finite index
set $J$. Thus $r_{AB}$ uses row index $(a,b)$ and column index
$(c,e)$. View the array as a grid of slices
$X_{bc}=(F(a,b,c,e))_{a,e}$. The $BC$ bound puts all slices in a
space of dimension at most two. The proof turns this restriction
into a way to exchange $b$ and $c$ in a rank factorization.

The four lower bounds play two different roles. First, $r_A,r_D\ge2$
rule out a common column or row direction across all slices. This
lets us find a pivot by contracting separately in $b$ and $c$.
Next, $r_B,r_C\ge2$ make two families of contracted slices span
the entire slice space. That is what allows the exchange.

\begin{lemma}\label{lem:pivot}
If $r_{BC}\le2$ and $r_A,r_D\ge2$, then some $s,t\in K^J$ give
a matrix
\[
 M=\sum_{b,c}s_b t_c X_{bc}
\]
with a nonzero minor of order two.
\end{lemma}
\begin{proof}
Suppose all such minors vanish. Taking coordinate vectors
$s=e_b$ and $t=e_c$ shows that they vanish on each $X_{bc}$. For a fixed minor $m$ of order two write
\[
  [P,Q]_m=m(P+Q)-m(P)-m(Q).
\]
This polarization is symmetric and bilinear by expansion, even in
characteristic two. Our aim is to find two slices with a nonzero
pairing and then realize their sum by a permitted contraction.

\emph{Finding two slices with nonzero pairing.}
Choose $P=X_{bc}$ with $p=P_{ik}\ne0$, possible since $r_A\ge2$.
There are $Q=X_{b'c'}$ and indices $a,r$ such that
\[
 U_j=p Q_{aj}-P_{ak} Q_{ij}\quad\text{satisfies}\quad U_r\ne0 .
\]
Otherwise the $A$ flattening multiplied by $p$ would be an outer
product with first factor $(P_{ak})_a$. Since all minors of order
two of $P$ vanish, $Q$ cannot be a multiple of $P$. These two
slices span all slices, viewed as rows of the $BC$ flattening.
Indeed a second column can be chosen with $(i,k)$ to give a
nonzero minor on the two rows, since otherwise they would be
proportional. Interpolation on those columns recovers every row
by vanishing of the minors of order three.

If $[P,Q]_m=0$ for every $m$, we have, for every $j,h$,
\[
 p U_j=P_{ij} U_k,\qquad U_r Q_{hj}=U_j Q_{hr}.
\]
Indeed, for the minor $m$ on rows $i,a$ and columns $k,j$,
\begin{equation}\label{eq:polar}
 pU_j-P_{ij}U_k=p[P,Q]_m-Q_{ik}m(P).
\end{equation}
The second identity
uses the minors of $Q$ on columns $r,j$ with row pairs $a,h$
and $i,h$. Thus
\[
 U_r p Q_{hj}=p U_j Q_{hr}=P_{ij}U_k Q_{hr}=U_r P_{ij}Q_{hk}.
\]
Cancel $U_r$. The same relation $p P_{hj}=P_{ij}P_{hk}$ holds
for $P$, hence for every slice in place of $Q$.
This would make the $D$ flattening have rank at most one.
We have found a minor $m$ with $[P,Q]_m\ne0$.

\emph{Making the two choices independently.}
Any two slices sharing either index have zero pairing, since their
sum is a permitted contraction. Each cross term $X_{bc'}$ and
$X_{b'c}$ therefore pairs to zero with both $P$ and $Q$.
Such a slice must vanish. In fact it is a linear combination of
$P,Q$, and the two pairings recover its two coefficients up to
the nonzero factor $[P,Q]_m$, since
$[P,P]_m=[Q,Q]_m=0$. Taking $s=e_b+e_{b'}$ and
$t=e_c+e_{c'}$ now gives $M=P+Q$, with
$m(M)=[P,Q]_m\ne0$. This contradiction uses no division by two.
\end{proof}

\begin{lemma}\label{lem:propagation-pivot}
In the four-index setting above, suppose $r_{AB},r_{BC}\le 2$
and $r_B,r_C\ge 2$.
If some $s,t\in K^J$ give a matrix
$M=\sum_{b,c}s_b t_c X_{bc}$ with a nonzero minor of order two,
then $r_A,r_B,r_C,r_D,r_{AC}\le 2$.
\end{lemma}

\begin{proof}
Let $I_0=(i,j)$ and $L=(k,l)$ be the ordered row and column pairs of
the chosen minor, and put $N=M_{I_0,L}$. We will recover $X_{bc}$ from
the two families
\[
 P_b=\sum_c t_c X_{bc},\qquad Q_c=\sum_b s_b X_{bc}.
\]
The model is the skeleton decomposition through a nonsingular
submatrix. For matrices $X,Y$, take the columns $L$ of $X$ and
the rows $I_0$ of $Y$ and join them through the inverse pivot,
\[
 g(X,Y)=X_{*,L}N^{-1}Y_{I_0,*}=R(X)S(Y).
\]
Here the stars in the subscripts denote all rows or all columns.
Thus $S(Y)$ consists of rows
$i,j$ of $Y$, and row $a$ of $R(X)$ is
\[
 \frac{1}{\det N}\bigl(
 X_{ak}M_{jl}-X_{al}M_{jk},\
 M_{ik}X_{al}-M_{il}X_{ak}\bigr).
\]
We will show that the bilinear map $g$ has $M$ as a two-sided
identity on the slice space. In dimension at most two this forces
symmetry. The values of $g$ may be viewed in the ambient matrix
space throughout, so the argument needs no closure assumption.

Adjoin a value $*$ to each of $b,c$ in the $AB$ flattening, taking
the indicated linear combinations of rows and columns. The blocks
at $(b,*)$, $(*,c)$ and $(*,*)$ are $P_b,Q_c,M$, respectively.
These additions amount to left and right multiplication,
so the enlarged matrix still has rank at most two. Its rows
$(i,*),(j,*),(a,b)$ and columns $(*,k),(*,l),(c,e)$ give
\begin{equation}\label{eq:augment}
 \det\begin{pmatrix}
  N & (Q_c)_{I_0,e} \\
  (P_b)_{a,L} & (X_{bc})_{ae}
 \end{pmatrix}=0 .
\end{equation}
Expanding this determinant and dividing by $\det N$ gives
\begin{equation}\label{eq:recover-blocks}
 X_{bc}=g(P_b,Q_c).
\end{equation}

Set $U=\operatorname{span}\{X_{bc}: b,c\in J\}$. This is the row
space of the $BC$ flattening, so $\dim U\le 2$. By
\eqref{eq:recover-blocks}, the row indexed by $b$ in the $B$
flattening is the image of $P_b$ under the linear map
$X\mapsto (g(X,Q_c)_{ae})_{a,c,e}$. Hence
\begin{equation}\label{eq:span-rows}
 2\le r_B\le\dim\operatorname{span}\{P_b:b\in J\}\le\dim U\le 2 .
\end{equation}
The map $Y\mapsto(g(P_b,Y)_{ae})_{a,b,e}$ gives the same inequalities
for $r_C$ and the $Q_c$. Thus each family spans $U$.

Summing \eqref{eq:recover-blocks} against $s_b$ or $t_c$ gives
$g(M,Q_c)=Q_c$ and $g(P_b,M)=P_b$. By linearity,
\begin{equation}\label{eq:unit-blocks}
 g(M,X)=X=g(X,M)\qquad(X\in U).
\end{equation}
Consequently
\begin{equation}\label{eq:unit-symmetry}
 g(X,Y)=g(Y,X)\qquad(X,Y\in U).
\end{equation}
Indeed, if $X$ is a multiple of $M$, use \eqref{eq:unit-blocks}.
Otherwise $X,M$ form a basis of $U$, since $M\ne 0$. The two linear
maps in $Y$ agree at both basis vectors.

Equations \eqref{eq:recover-blocks}, \eqref{eq:unit-blocks}
and \eqref{eq:unit-symmetry} yield
\[
 X_{bc}=R(M)S(X_{bc})=R(X_{bc})S(M)=R(Q_c)S(P_b).
\]
Each product gives a sum of two outer products. The first
factorization separates $a$ from
$(b,c,e)$, the second separates $e$ from $(a,b,c)$, and the third
separates $(a,c)$ from $(b,e)$. This proves the three rank bounds.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:cross}]
Take $J$ to be the set of all full assignments. Define
\[
 F(a,b,c,e)=T\bigl((b*_E a)*_S(c*_E e)\bigr).
\]
In this expression the entries on $A,B,C,D$ are supplied by
$a,b,c,e$, respectively. Each of the seven flattenings indexed
by $A,B,C,D,AB,BC,AC$ has the same rank as the corresponding
flattening of $T$. Indeed, use the padded matrix of
Lemma~\ref{lem:flat}. Repeating its row assignment on all row
blocks and its column assignment on all column blocks realizes
it as a submatrix of the array flattening. Conversely, combining
the row assignments on their prescribed blocks and doing the
same for the columns gives the array flattening by selection
with repetition from the padded matrix. Both operations are
rank nonincreasing.

Lemma~\ref{lem:pivot} supplies a contraction for
Lemma~\ref{lem:propagation-pivot}. We conclude that the four
individual block ranks and $r_{AC}$ are at most two.
Up to reversal, every nonconstant union of blocks is one of
$A,B,C,D,AB,BC,AC$. Constant cuts have rank at most one.
\end{proof}

\section{Generating all cuts}\label{sec:generate}

Two cuts \emph{cross} when all four intersections of their sides
are nonempty. For background on families of sets closed under
operations on crossing pairs see Bui-Xuan
\cite[Definitions 2.13 and 3.1]{BX}. We need the following
direct generation argument.

\begin{lemma}\label{lem:closure}
On a finite set of at least four points, let $\mathcal G$ contain
the constant cuts and all tests from a list satisfying \eqref{eq:W}.
Suppose $\mathcal G$ is closed under reversal and every Boolean
combination of two crossing members. Then $\mathcal G$ contains
all cuts.
\end{lemma}
\begin{proof}
We identify cuts with their sides labelled one. Two members
including a common point and excluding a common point have
intersection and union in $\mathcal G$. Indeed, they either
cross or are nested.

First prescribe the labels $1,1,0,0$ on four distinct points
$x,y,z,u$. Take tests for the two pairs $(x,z),(y,u)$ and for
$(x,u),(y,z)$, each oriented to include $x$. If either includes
$y$, it has the required labels. Otherwise the two tests give
the patterns $11,00,01,10$ on $x,y,z,u$, respectively. They
cross, and testing equality of their bits gives the desired cut.

Fix $x,y$ and a point $u$ outside this pair. As $z$ ranges over
the other points, intersect the cuts just obtained. There is at
least one such $z$. Each cut includes $x$ and excludes $u$, so
the intersection belongs to $\mathcal G$ and is exactly $\{x,y\}$.
Finally, for any nonempty proper side choose $x$ inside and $u$
outside. To obtain $\{x\}$ intersect $\{x,y\}$ and $\{x,z\}$ for
distinct $y,z$ outside $\{x,u\}$. Now take successive unions with
$\{x,y\}$ for the other desired points $y$, always including $x$
and excluding $u$.
\end{proof}

\begin{proposition}\label{prop:many}
Suppose $T$ has at least four active axes.
If $T$ passes a list satisfying \eqref{eq:W}, every cut has
rank at most two.
\end{proposition}
\begin{proof}
Let $\mathcal G$ consist of cuts on the active axes that
extend to cuts of rank at most two. It contains the constants and
the restricted tests, and is closed under reversal. The restricted
tests still satisfy \eqref{eq:W}.

If two members cross, take their extensions of rank at most two.
Each of the four blocks contains an active axis and excludes
another. By Lemma~\ref{lem:active} its rank is at least two.
Proposition~\ref{prop:cross} now supplies the required Boolean
combinations. Lemma~\ref{lem:closure} gives all cuts on the active
axes. Since rank is unchanged by relabelling the inactive axes,
every cut on $I$ has rank at most two.
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{thm:tensor}]
Assume \eqref{eq:W} and \eqref{eq:T}, and take any passing tensor.
Proposition~\ref{prop:many} handles the case of at least four
active axes. For at most three, the binary labels are distinct
by Lemma~\ref{lem:bound} since $d\ge4$, so Lemma~\ref{lem:few}
applies. This is the only use of \eqref{eq:T} in the sufficiency proof.
Lemma~\ref{lem:flat} also gives the assertion for differences. Together with
Theorem~\ref{thm:witness} this proves both equivalences.
\end{proof}

\section{How many tests are needed?}\label{sec:log}

Theorem~\ref{thm:tensor} reduces this question to the choice of binary
rows. We first consider the strongest requirement
\begin{equation*}\tag{S}\label{eq:S}
 D_{ij}\cap D_{rs}\ne\varnothing\quad\text{for }i\ne j,\ r\ne s .
\end{equation*}
It implies both \eqref{eq:W} and \eqref{eq:T}. When all dimensions
are at least three the converse holds. Indeed \eqref{eq:T} covers
shared endpoints, and pairs repeated up to reversal are separated
by distinctness of the rows. Thus \eqref{eq:S} is exactly the criterion
for a list to work for all allowed dimensions at once.

\begin{lemma}\label{lem:monotone}
The set of possible lengths of universal lists depends only on $d$
and $g=\#\{i:n_i\ge3\}$. Decreasing either or both parameters within
$4\le d$ and $0\le g\le d$ can only enlarge this set. These statements
hold whether or not constant cuts are allowed.
\end{lemma}
\begin{proof}
Embed the smaller set of axes into the larger, mapping its $g$
axes of dimension at least three to distinct axes of dimension
at least three. Map the remaining axes injectively to unused
positions. Restriction preserves \eqref{eq:W} and every required
instance of \eqref{eq:T}. In particular we may change the field.
Some columns may become constant, but distinct rows guarantee
at least one nonconstant column. Replace all constant columns by
copies of it. No separation is lost. This replacement also
preserves \eqref{eq:S}.
\end{proof}

\paragraph{A lower bound by deletion.}
If every two rows differ in more than $t$ columns, deleting any
$t$ columns leaves distinct rows. Hence $d\le2^{k-t}$ and
$k\ge m+t$ for $m=\lceil\log_2 d\rceil$.
Lemma~\ref{lem:bound} permits $t=\lceil\log_2(d-2)\rceil-1$
under \eqref{eq:W}, or $t=m-1$ under \eqref{eq:S}.

\paragraph{Choosing the cuts.}
Assign distinct points of $V=\mathbb F_2^m$ to the axes.
Each linear form $x\mapsto a\cdot x$ gives a cut separating
exactly the pairs on whose difference it takes value one.
A form \emph{covers} $(u,v)$ if it takes value one on both.
For \eqref{eq:S} it suffices to cover all ordered pairs of nonzero
vectors, including repetitions. Kabatiansky
\cite[pp.~60--61, eqs.~(2)--(4), Russian original]{Kab}
uses this criterion to count generator matrices. We choose forms greedily.

\begin{lemma}\label{lem:quarter}
Some form covers at least a quarter of any set of such pairs.
\end{lemma}
\begin{proof}
Fix $(u,v)$. Some form takes value one on $u$, and some form
takes value one on $v$, by choosing nonzero coordinates.
If neither works for both, their sum does. Thus the map
$a\mapsto (a\cdot u,a\cdot v)$ has a nonempty fibre at $(1,1)$.
Each nonempty fibre injects into that one by translation,
subtracting a representative and adding a representative over
$(1,1)$. There are at most four fibres. Thus at least a quarter
of the forms cover the fixed pair. Summing over the pairs and
averaging over the forms gives the claim.
\end{proof}

\begin{proposition}\label{prop:parity}
For $m\ge2$ and $d\le2^m$, a list of $k$ cuts satisfying
\eqref{eq:S} exists whenever
\begin{equation}\label{eq:greedy}
  3^k(2^m-1)^2 < 2\cdot4^k .
\end{equation}
This holds in particular for $k=5m-2$.
\end{proposition}
\begin{proof}
At each step choose a form as in Lemma~\ref{lem:quarter}
for the still uncovered pairs. After $k$ steps there remain
at most $(3/4)^k(2^m-1)^2$ pairs. If any off-diagonal pair
remains then its reverse also remains. If $(u,u)$ remains,
then $(u,v)$ remains for every nonzero $v$, and some $v\ne u$
exists since $m\ge2$. Thus fewer than two remaining pairs
means none. Every two nonzero differences are therefore covered.
Finally $4\cdot3^5<4^5$ gives $3^{5m}2^{2m}<4^{5m}$.
Reducing the exponent $5m$ by two in the ratio $(3/4)^{5m}$
multiplies it by $16/9<2$, giving \eqref{eq:greedy}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:log}]
Deletion gives the lower bounds. Proposition~\ref{prop:parity}
and replacement of constant cuts give one list for all fields
and dimensions. Thus the minimum exists. By Lemma~\ref{lem:monotone}
the minimum length for larger parameters remains feasible for
smaller ones, proving monotonicity.
Since $1\le\log_2 d\le m<\log_2 d+1$, our estimates
imply $\log_2 d\le\tau(d,g)\le10\log_2 d$, even if the field and
the dimensions vary with $d$.
\end{proof}

Borello, Schmid and Scotti \cite[Theorem 3.12]{BSS} give a
probabilistic existence bound for binary linear codes with intersecting
supports of nonzero words. Our lower bound allows arbitrary binary
labels. We make no claim of an optimal logarithmic constant.

\section{Exact counts through eight axes}\label{sec:small}

Even at five axes the answer depends on how many dimensions exceed
two. Table~\ref{tab:small} records the full dependence for $4\le d\le8$.

\begin{table}[htb]
\centering
\begin{tabular}{@{}c*{9}{c}@{}}
\toprule
 &\multicolumn{9}{c}{$g$}\\
\cmidrule(l){2-10}
$d$ &0&1&2&3&4&5&6&7&8\\
\midrule
4 &2&3&3&3&3\\
5 &4&5&5&5&5&6\\
6 &4&5&5&6&6&6&6\\
7 &6&6&6&6&6&6&6&6\\
8 &6&6&6&6&6&6&6&6&6\\
\bottomrule
\end{tabular}
\caption{The minimum $\tau(d,g)$ over any field, with $g$ axes of
dimension at least three. Blank cells have $g>d$.}
\label{tab:small}
\end{table}

\begin{lemma}\label{lem:anchors}
Suppose a binary array satisfying \eqref{eq:W} has at least five rows. If three
of the rows each have distance at least three from every other
row, then there are at least six columns.
\end{lemma}
\begin{proof}
All rows are distinct by Lemma~\ref{lem:bound}. Assume at most five columns and choose any fourth row. In each
triple of these four rows, the sum of the three distances is
even, since a column contributes zero or two. The sum is therefore
at least ten. Summing over the four triples counts each distance
twice, so the six distances total at least twenty. Each column
contributes at most four, with equality only for a balanced split.
Thus every column is balanced, and the fourth bit is the sum
modulo two of the first three. Two different fourth rows are
impossible.
\end{proof}

\begin{proposition}\label{prop:small}
The minima for $4\le d\le8$ are given by Table~\ref{tab:small}.
\end{proposition}
\begin{proof}
For the upper bounds, use the following arrays. Each entry is
a row written as an integer with $k$ binary digits, least significant
bit first. In each line use the first $g$ positions for the axes
of dimension at least three.
\[
\begin{array}{c@{\qquad}c@{\qquad}c@{\qquad}l}
d&g&k&\text{rows}\\ \hline
4&0&2&0,1,2,3\\
4&4&3&0,3,5,6\\
6&0&4&0,3,5,10,12,15\\
5&4&5&3,12,21,26,0\\
6&2&5&21,26,0,3,12,15\\
8&8&6&0,21,38,51,56,45,30,11
\end{array}
\]
For each ordered quadruple of distinct positions, the two
differences of the first and last pairs have a common nonzero
bit, taking differences modulo two in each digit. The same check
works for pairs sharing one of the first $g$ positions. These
finite substitutions are verified by \lean{small\_arrays}.
Restriction as in Lemma~\ref{lem:monotone} supplies the other entries.
For eight points, a six-cut example already appears in
Condon et al.~\cite[Example~3.5]{CCSS}.

For the lower bounds, Theorem~\ref{thm:log} gives at least two
tests at four axes and at least four at five or six axes.
If $d=4$ and $g>0$, fix an axis $i$ of dimension at least three.
By \eqref{eq:distance} each other row must differ from $x_i$
in at least two columns. With only two columns all three would
be identical.

For $d\ge5$ and $g>0$, retain five axes including such an $i$.
Suppose there are at most four tests. Pad to four with constants
and reverse columns to make $x_i=0$. Here is the complete finite
check for the other four words $a,b,c,e$. For words $u,v$ write
$u\sim v$ if they share a one. Write $M(u,v,w)$ for
\[
 u\sim(v+w),\qquad v\sim(u+w),\qquad w\sim(u+v),
\]
where addition is bitwise modulo two. Run $a,b,c,e$ independently
over the sixteen four-bit words. Require all six pairs of these
words to satisfy $\sim$, which is \eqref{eq:T} at $i$.
Require $M$ for each of their four triples, which is
\eqref{eq:W} on quadruples containing $i$. Finally require
\[
 (a+b)\sim(c+e),\quad(a+c)\sim(b+e),\quad(a+e)\sim(b+c).
\]
No tuple passes. The declaration \lean{four\_bit\_exclusion}
checks these predicates by kernel reduction, with no symmetry
assumptions. Thus five tests are necessary.

Finally \eqref{eq:distance} supplies three rows as in
Lemma~\ref{lem:anchors} if $d=5$ and $g=5$, if $d=6$ and
$g\ge3$, or whenever $d\ge7$. In those cases three rows have
$2^{d_{ij}}\ge5$ against every other row. This gives the
remaining lower bounds.
\end{proof}

\section{Fifteen columns}\label{sec:construction}

We now separate the problem on binary arrays from the tensor
argument. Here $d$ can be any number of points. The exact bounds
coincide for the weakest and strongest separation requirements.

\begin{theorem}\label{thm:max}
For $k=15$, an array satisfying \eqref{eq:W} exists exactly when $d\le64$.
The same equivalence holds for \eqref{eq:S}. For $k\le14$,
condition~\eqref{eq:W} implies $d\le63$. In particular, with $64$ points
the minimum number of cuts is $15$ in both problems.
\end{theorem}

Kabatiansky \cite[p.~61, Russian original]{Kab} treats separation
with and without repeated endpoints. Both \eqref{eq:W} and \eqref{eq:S}
require separation \emph{within} each pair. We seek exact finite bounds
at fifteen columns and at $64$ rows.
Lemma~\ref{lem:condon} relates \eqref{eq:S} to the two-set case of the reduction
to pairs in Condon, Coskey, Serafin and Stockdale
\cite[Definitions 3.1 and 3.3 and the observation after 3.3]{CCSS}.

Bartoli and Borello \cite[Example 4.1 and Table 1]{BB} give a
binary linear construction by concatenation. Chubenko and Kurz
\cite[p.~13]{CK} treat the minimum length for binary linear
minimal codes of dimension six, and the linear intersecting-code
table of Borello, Schmid and Scotti \cite[Table 2]{BSS} gives
length fifteen in that dimension. Theorem~\ref{thm:max} shows that
the same length remains optimal when arbitrary binary arrays are
allowed and only disjoint pairs must be separated.

The distance bound in Lemma~\ref{lem:bound} requires distance at
least six for either 64 or 65 rows. The distinction between
separation and distance is substantial. At length fifteen the
distance requirement alone allows twice as many rows as \eqref{eq:W}.
At length fourteen even the exact distance distribution we derive
below occurs in a binary array. We will need both the inequalities
from Delsarte's method \cite[eq.~(23)]{Sch} and the projections
forced by \eqref{eq:W}.

\begin{lemma}\label{lem:condon}
An array satisfies \eqref{eq:S} if and only if, whenever some cut is
nonconstant on each of two subsets of $I$, some column of the array
is nonconstant on each of them.
\end{lemma}
\begin{proof}
A cut nonconstant on each subset supplies a separated pair in each,
so \eqref{eq:S} suffices. Conversely any two pairs can be separated
simultaneously. For overlapping pairs isolate a common endpoint.
For disjoint pairs put one endpoint of each on the same side and the
other two on the opposite side. Apply the stated property to the
two pairs as subsets.
\end{proof}

The construction concatenates a $[5,3,3]$ MDS outer code over
$\mathbb F_4$ with the binary $[3,2,2]$ simplex code, as in
\cite[Example~4.1]{BB}. The outer distance forces a common symbol
position for two pairs. The inner distance then forces a common bit.
We use bit coordinates to check both statements directly.

\begin{proposition}\label{prop:construction}
There is an array of $64$ binary rows of length $15$ satisfying
\eqref{eq:S}.
\end{proposition}
\begin{proof}
Use the four symbols $00,01,10,11$. Let $+$ denote bitwise exclusive
or, and write $R(u,v)=(v,u+v)$. For each triple of symbols $(a,b,c)$
form the five symbols
\begin{equation}\label{eq:outer}
 a,\quad c,\quad a+b+c,\quad a+Rb+R^2c,\quad a+R^2b+Rc.
\end{equation}
With $(u,v)=u+v\omega$ and $\omega^2=\omega+1$, $R$ is multiplication
by $\omega$. Thus \eqref{eq:outer} evaluates $a+bx+cx^2$ at
$0,\infty,1,\omega,\omega^2$, taking $c$ at infinity.

Two different inputs differ in at least three output positions.
The difference $(00,10,00)$ attains three.
Here is a direct finite check. The map preserves bitwise addition by
the rule for $R$, so it suffices to check nonzero input differences.
For each of the $4^3$ triples, skip $(00,00,00)$ and compare the
five expressions in \eqref{eq:outer} with $00$. The sum of the five
indicators of inequality is at least three in each case.
The declaration \lean{outer\_weight} verifies these substitutions
by kernel reduction.

Given two pairs, each consisting of distinct inputs, there is thus
a position where both pairs differ, since two sets of size at least
three in a five-element set
intersect. Replace every symbol $(u,v)$ by the three bits
$(u,v,u+v)$. Two unequal symbols differ in two of the three bits,
so any two pairs of unequal symbols have a common separating bit.
At the common symbol position, this bit separates both input pairs,
proving \eqref{eq:S}. The checks are \lean{inner\_distance} and
\lean{inner\_intersects}.
\end{proof}

For $d\le64$ select any $d$ rows. This preserves \eqref{eq:S},
so Theorem~\ref{thm:tensor} supplies universal tests whenever
$d\ge4$. To prove optimality we use only \eqref{eq:W}.

\subsection{What minimum distance permits}

\begin{theorem}\label{thm:distance}
With minimum distance at least six, a binary array of length $14+h$
has at most $64\cdot 2^h$ rows for $h\ge0$. Equality is attained
for $h=0,1,2$. In particular there are nonlinear arrays of sizes
$64\times14$ and $65\times15$ with minimum distance six. In the first,
each row has $42,7,14$ neighbours at distances $6,8,10$, respectively.
Both arrays fail \eqref{eq:W}.
\end{theorem}

For minimum distance six alone, Best et al.~\cite[1976 report, Table~1,
p.~23]{Best} list the maxima $64,128,256$ at lengths $14,15,16$.
We prove these values directly to compare them with the bounds under
\eqref{eq:W} in Theorem~\ref{thm:max}. We obtain the examples by shortening a
code with the parameters of the Nordstrom--Robinson code. For Snover's
classification of binary $(16,256,6)$ codes up to equivalence, see
\cite[Introduction]{GP}. The proof uses no classification.

\begin{proof}[Construction for Theorem~\ref{thm:distance}]
Represent a length-sixteen row by an integer, reading bits from the
least significant end. Form $A_a$ for $0\le a<32$ by taking the
exclusive or of the following masks selected by the five bits of $a$,
in order from low to high,
\[
 52428,\quad61680,\quad65280,\quad43690,\quad65535 .
\]
For $0\le b<8$ take $B_b$ from the ordered list
\[
 0,\quad27328,\quad50848,\quad9448,\quad29224,\quad47176,
 \quad7816,\quad23648 .
\]
Write $\oplus$ for exclusive or and give row $8a+b$ the value
$A_a\oplus B_b$. Since $A_a\oplus A_{a'}=A_{a\oplus a'}$, it suffices
to check the weights of $A_a\oplus B_b\oplus B_{b'}$, skipping
$a=0$ with $b=b'$. In each case at least six bits are set. This
finite check is \lean{mask\_weight}. The kernel counts bits by
adding the low bit and continuing with the quotient by two, for
sixteen steps.

Shorten twice, each time retaining rows with initial bit zero and
deleting that bit. The first step retains exactly $a<16$, the
second exactly $a<8$. Distances between retained rows are unchanged.
This gives $128$ rows of length $15$ and $64$ of length $14$. For
the $65$-row example keep rows $0$ through $64$ after the first step.
Rows $0,1$ have distance six throughout.

In both examples the sum of rows $1,2$ modulo two is absent, and
no column separates both pairs $(0,1)$ and $(2,55)$. These two
checks by substitution are \lean{short\_nonlinear} and
\lean{short\_missed}. We prove the upper bound in
Section~\ref{sec:fourteen}, immediately after
Proposition~\ref{prop:distribution}, which gives the distance counts.
\end{proof}

\paragraph{How separation changes the bounds.}
A projection onto $D_{ij}$ already gives a minimum distance bound.
With $65$ points, a pair at distance six leaves $63$ rows for $64$ patterns. This forces the endpoints to agree with a
majority vote on every two columns in $D_{ij}$. Counting incidences at the endpoints now
bounds the number of pairs at distance six. A distance polynomial gives a lower bound
that contradicts it. For $64$ points and $14$ columns a different
polynomial forces a precise distribution. A second projection then has
too few available patterns.

\section{The majority rule for 65 rows}\label{sec:majority}

Suppose that $d=65$ and \eqref{eq:W} holds. We keep $k$ arbitrary
until Proposition~\ref{prop:upper}. Since $d-2=63>2^5$, Lemma~\ref{lem:bound} gives
$d_{ij}\ge6$ when $i\ne j$. Call a pair at distance six an
\emph{edge}, and write
\begin{equation}\label{eq:N}
 N=\sum_{i,j\in I}\one_{\{d_{ij}=6\}}
\end{equation}
for the number of ordered edges. We will bound $N$ by controlling
the edges incident to a given row that use a given column.

\subsection{Voting on two columns}
For $a,b\in H$, each row votes according to whether its bits in $a,b$
are equal or different. Let
\[
 W_i(a)=\{b\in H:\text{at least 33 rows vote as row }i
                 \text{ does on }a,b\}.
\]
In particular $a\in W_i(a)$.

\begin{lemma}\label{lem:vote}
Let $ij$ be an edge, put $D=D_{ij}$ and take $a\in D$.
The two endpoints are in the majority for every vote on $a,b$ with
$b\in D$. Moreover,
\begin{equation}\label{eq:count}
 W_i(a)\cap W_j(a)=D,\qquad W_i(a)\cup W_j(a)=H,\qquad
 |W_i(a)|+|W_j(a)|=k+6 .
\end{equation}
\end{lemma}
\begin{proof}
For $b\in D$ the endpoints vote alike since both bits change.
If $a=b$ the vote is unanimous. Otherwise the rows voting the
opposite way are distinct from both endpoints. Their projections to
$D$ are distinct by Lemma~\ref{lem:bound}. Among these rows, the bit
at $a$ determines the bit at $b$ since their votes are the same.
Consequently they remain distinct on $D\setminus\{b\}$, so there are
at most $2^5=32$ such rows. The endpoints have won the vote.
If $b\notin D$, precisely one of the bits changes, and the two
endpoints vote differently. Exactly one of their votes is in the
majority. This proves both set identities, and the cardinalities sum
to $k+6$.
\end{proof}

The point of voting is that $W_i(a)$ is fixed before one chooses a
neighbour of $i$. Every edge through $i$ using $a$ must fit inside
that same set. Figure~\ref{fig:vote} shows how to choose the endpoint
at which this restriction is useful.

\begin{figure}[htb]
\centering
\begin{tikzpicture}[x=0.59cm,y=0.65cm,font=\small]
\fill[ink!10] (4,1.08) rectangle (10,1.92);
\fill[ink!10] (4,.08) rectangle (10,.92);
\draw[very thick,ink] (0,1.08) rectangle (10,1.92);
\draw[thick] (4,1.08)--(4,1.92) (10,.08)--(10,.92);
\draw[dashed,very thick] (4,.08) rectangle (15,.92);
\node[left] at (0,1.5) {$W_i(a)$};
\node[left] at (0,.5) {$W_j(a)$};
\node at (2,1.5) {$4$};
\node at (7,1.5) {$6$};
\node at (7,.5) {$6$};
\node at (12.5,.5) {$5$};
\node at (7,2.52) {$D_{ij}\ni a$};
\node at (2,2.52) {$i$ only};
\node at (12.5,2.52) {$j$ only};
\node[right,ink] at (15,1.5) {$4+6=10$};
\node[right] at (15,.5) {$6+5=11$};
\end{tikzpicture}
\caption{A schematic split in \eqref{eq:count} at $k=15$. The six central
columns belong to both sets. In this illustration $|W_i(a)|=10$ and
$|W_j(a)|=11$, so we count the incidence at $(i,a)$ in
Proposition~\ref{prop:upper}.}
\label{fig:vote}
\end{figure}

\subsection{A packing at the smaller endpoint}

\begin{lemma}\label{lem:packing}
Fix $i,a$ with $|W_i(a)|\le10$. At most three neighbours $j$ of
$i$ have $a\in D_{ij}$.
\end{lemma}
\begin{proof}
Put $W=W_i(a)$ and $w=|W|$. Each such neighbour provides a six-element
set $F_j=D_{ij}\subseteq W$ containing $a$. For two distinct neighbours,
\begin{equation}\label{eq:triangle}
 2|F_j\cup F_\ell|=d_{ij}+d_{i\ell}+d_{j\ell}\ge18 .
\end{equation}
Indeed each column contributing to the union contributes twice to the
sum, since its three bits take exactly two values. Put $P_j=W\setminus
F_j$. These sets have size $w-6$, lie in $W\setminus\{a\}$ and meet
pairwise in at most $w-9$ points. If there were four of them their
union would have size at least
\[
 4(w-6)-6(w-9)=30-2w\ge10.
\]
For this lower bound, add the sets one at a time and subtract at each
step the sum of the intersections with all earlier sets. The available
space has size $w-1\le9$.
\end{proof}

\begin{proposition}\label{prop:upper}
If $k=15$, then $N\le65\cdot15$.
\end{proposition}
\begin{proof}
For an edge $ij$, let $C_{ij}$ count the columns $a\in D_{ij}$ for
which $|W_i(a)|\le10$. Put $C_{ij}=0$ for a nonedge.
Since $k+6=21$, at each $a\in D_{ij}$ at least one endpoint meets
the size bound by \eqref{eq:count}. Thus $C_{ij}+C_{ji}\ge6$ on
every edge. Lemma~\ref{lem:packing} gives $\sum_j C_{ij}\le15\cdot3$
at each $i$. Summing over ordered pairs gives
\[
 6N\le \sum_{i,j}(C_{ij}+C_{ji})
    =2\sum_{i,j}C_{ij}\le2\cdot65\cdot15\cdot3. \qedhere
\]
\end{proof}

\section{Positive kernels and the fifteen-column bound}\label{sec:kernel}

Return to arbitrary lengths and sizes. Set $s_{ia}=(-1)^{x_i(a)}$ and
write
\begin{equation}\label{eq:dot}
 z_{ij}=\sum_{a\in H}s_{ia}s_{ja}=k-2d_{ij},
 \qquad p_{ij}=(-1)^{d_{ij}} .
\end{equation}
Throughout Sections~\ref{sec:kernel} and~\ref{sec:fourteen} a kernel is
a map $L:I\times I\to\mathbb Z$. Products and powers are entrywise.
We call $L$ positive if
$\sum_{i,j}w_i w_j L_{ij}\ge0$ for all integral weights $w_i$.

\begin{lemma}\label{lem:kernel}
The kernels $z$, $z^2-k$, $z^3$ and $p$ are positive, and multiplying
a positive kernel by $p$ or by $z$ preserves positivity.
\end{lemma}
\begin{proof}
A kernel $v_i v_j$ with integer $v_i$ gives the square
$(\sum_i w_i v_i)^2$. Multiplying another positive kernel by
$v_i v_j$ just replaces $w_i$ by $w_i v_i$. Sums preserve positivity.
Now $z$ is a sum of these kernels, and $p$ is one such kernel with
$v_i=\prod_a s_{ia}$. This proves the assertions involving products,
including positivity of $z^3$. In the double sum for $z^2$, equal
column indices contribute $k$. The remaining ordered pairs give
kernels with $v_i=s_{ia}s_{ib}$.
\end{proof}

\begin{lemma}\label{lem:cubic}
The kernel $z^3-(3k-2)z$ is positive.
\end{lemma}
\begin{proof}
Expand the cube as an ordered triple sum. For each of the three
equalities between two column indices, the sum over triples satisfying
that equality is $kz$. The all-equal triples contribute $z$ and have
been counted three times. Removing the repeated indices therefore
leaves $z^3-(3k-2)z$. Each remaining triple gives a square by the
argument of Lemma~\ref{lem:kernel}.
\end{proof}

For the two lengths used below the first three nonconstant binary Krawtchouk
polynomials, in binomial normalization, are
$z$, $(z^2-k)/2$ and $(z^3-(3k-2)z)/6$.
The preceding lemmas let us work directly with their integer
multiples and with their products by the parity sign $p$.
This gives separate control of odd and even distances.

\begin{proposition}\label{prop:lower}
For $65$ binary rows of length $15$ at mutual distance at least six,
the ordered count in \eqref{eq:N} satisfies
\[
 384N\ge65\cdot6360 .
\]
\end{proposition}
\begin{proof}
We seek a kernel with nonnegative total and a common negative upper
bound on its off-diagonal entries except at distance six. The exception
will measure $N$. At distance $t$ let $z=15-2t$ and $p=(-1)^t$.
To keep the excess at six while bounding all larger distances,
choose cubics with roots at or between the required values. Set
\[
 F(t)+216=
 \begin{cases}
 (z+1)(z+5)(z+9), & t\text{ even},\\
 (z-1)(z+7)(z+9), & t\text{ odd}.
 \end{cases}
\]
Combining the two expansions with the parity sign gives
\begin{equation}\label{eq:F}
 F(t)=z^3+15(z^2-15)+53z+6zp+54p.
\end{equation}
Its sum over all ordered row pairs is nonnegative by
Lemma~\ref{lem:kernel} with all weights one. We have $F(0)=7464$ and
\[
 F(t)\le -216+384\cdot\one_{\{t=6\}}\quad(6\le t\le15).
\]
These are direct integer substitutions in \eqref{eq:F}. The bonus
at six is the only term requiring information beyond the minimum
distance. Summing gives
\[
 0\le \sum_{i,j}F(d_{ij})
 \le 65(7464-64\cdot216)+384N .
\]
This yields the stated bound.
\end{proof}

In particular the upper and lower bounds for $N$ are incompatible,
since $384\cdot15<6360$. Hence \eqref{eq:W} excludes $65$ rows of
length $15$. Restricting to $65$ rows and extending shorter arrays
with constant columns preserves \eqref{eq:W}. This proves the upper
bound for every $k\le15$.

\section{Why fourteen columns fail at 64 rows}\label{sec:fourteen}

Now assume $d=64$ and $k=14$. The projection estimate under
\eqref{eq:W} gives a minimum distance of at least six since $62>2^5$.
To use the projection again, we first need counts around a fixed row.

\begin{lemma}\label{lem:zero}
Let $L$ be a symmetric kernel that is positive in the sense of
Section~\ref{sec:kernel}. If
$\sum_{i,j}L_{ij}=0$, then $\sum_j L_{ij}=0$ for every $i$.
\end{lemma}
\begin{proof}
Use the weight $t$ at each point and add one at $i$. This gives
$2t\sum_j L_{ij}+L_{ii}\ge0$ for every integer $t$. Taking
$t=\pm(|L_{ii}|+1)$ proves the assertion.
\end{proof}

\begin{proposition}\label{prop:distribution}
In any array of $64$ binary rows of length $14$ with mutual distances
at least six, every row has exactly $42$, $7$ and $14$ other rows at
distances $6$, $8$ and $10$, respectively. No other distances occur
between distinct rows.
\end{proposition}
\begin{proof}
This time we seek a bound that exactly cancels the diagonal contribution,
leaving only $6,8,10$ as possible distances at equality. Thus for
$z=14-2t$ we want the formula for $G(t)+1920$ at even $t$ to have roots
$2,-2,-6$. At odd distances in the range we want strict negativity. One choice, with $p=(-1)^t$, is
\begin{equation}\label{eq:G}
 G(t)=81z+192(z^2-14)+25z^3+7p(z^3-40z)+71zp.
\end{equation}
Indeed, $G(t)+1920$ equals $32(z-2)(z+2)(z+6)$ for even $t$ and
$18z^3+192z^2+290z-768$ for odd $t$. By direct substitution
$G(0)=120960$ and, for $6\le t\le14$,
\[
 G(t)\le-1920,\qquad G(t)=-1920\ \Longrightarrow\ t\in\{6,8,10\}.
\]
The five summands have nonnegative totals by Lemmas~\ref{lem:kernel}
and~\ref{lem:cubic}, whereas
\[
 \sum_{i,j}G(d_{ij})\le64(120960-63\cdot1920)=0.
\]
The total is zero. No off-diagonal entry can be strictly below its
bound, so only distances $6,8,10$ occur between distinct rows.
Moreover, the totals for $z$ and $z^2-14$ vanish separately, since
a positive value for either would make the total for $G$ positive. Lemma~\ref{lem:zero} applied to $z$ and $z^2-14$
gives zero row sums for both. At any fixed row write $u,v,w$ for the
three counts in order. Including the diagonal contribution in the
last two equations gives
\[
 \begin{aligned}
  1+u+v+w&=64,\\
 14+2u-2v-6w&=0,\\
 182-10u-10v+22w&=0 .
 \end{aligned}
\]
Solving gives $(u,v,w)=(42,7,14)$.
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{thm:distance}]
For $M$ rows at length fourteen the same calculation gives
\[
 0\le\sum_{i,j}G(d_{ij})
 \le M(120960-1920(M-1))=1920M(64-M).
\]
Thus $M\le64$. Each extra column at most doubles the bound, since
we may split the rows by its bit and delete that column within
each class without reducing any distance there. The construction
in Section~\ref{sec:construction} attains the first three bounds,
and Proposition~\ref{prop:distribution} gives its distance counts
at length fourteen.
\end{proof}

\Needspace{4\baselineskip}
\begin{proposition}\label{prop:capacity}
No binary array with $64$ rows and $14$ columns satisfies \eqref{eq:W}.
\end{proposition}
\begin{proof}
Choose $i,j$ at distance six and write $D=D_{ij}$. We will restrict
the possible projections to $D$ by removing a distance class.
Of the $42$ rows
at distance six from $i$, discard $j$ and all rows at distance eight
from $j$. At least $42-1-7=34$ rows remain. For each remaining $\ell$,
\eqref{eq:triangle} in its identity form gives
\[
 |D\cap D_{i\ell}|=\frac{12-d_{j\ell}}2\in\{1,3\}.
\]
The set $D\cap D_{i\ell}$ records the projection of row $\ell$ relative to
the fixed row $i$ on $D$. By Lemma~\ref{lem:bound} these sets are
distinct. But their number is at most
$\binom61+\binom63=26$, a contradiction.
\end{proof}

The same restriction and padding argument as before gives the bound
for $k\le14$.

\begin{proof}[Conclusion of the proof of Theorem~\ref{thm:max}]
The construction in Section~\ref{sec:construction} supplies the
two existence statements. Sections~\ref{sec:kernel} and
\ref{sec:fourteen} give the corresponding upper bounds.
\end{proof}

\begin{corollary}\label{cor:essential}
If $64$ rows on $15$ columns satisfy \eqref{eq:W}, then for each
column there are two disjoint pairs for which it is the unique common
separating column. In particular the cuts are nonconstant and distinct
even up to reversal.
\end{corollary}
\begin{proof}
Deleting the specified column leaves fourteen, so by
Theorem~\ref{thm:max} some two disjoint pairs now have no common
separating column. The deleted column must have separated both.
It is therefore nonconstant. An identical or reversed column would
also separate both pairs.
\end{proof}

For any $d$, even below four, Theorems~\ref{thm:witness} and
\ref{thm:max} give the same threshold for the local witnesses.
Allowing constant cuts, a list of fifteen detects all of them
exactly when $d\le64$. Indeed, \eqref{eq:W} is necessary and
\eqref{eq:S} is sufficient.

\begin{proof}[Proof of Theorem~\ref{thm:count}]
By Theorem~\ref{thm:tensor}, a universal list satisfies \eqref{eq:W}.
Theorem~\ref{thm:max} rules out fourteen or fewer columns at
$64$ or more axes and fifteen columns at $65$ or more axes.
Conversely, the array under \eqref{eq:S} supplies fifteen tests
for every $4\le d\le64$. Replacing constant columns as in
Lemma~\ref{lem:monotone} gives one list of nonconstant cuts
for all fields and dimensions.
At $d=64$ and $k=15$, Corollary~\ref{cor:essential} shows
that every cut is already nonconstant and distinct up to reversal.
\end{proof}

Disjoint pairs alone force logarithmic growth and the exact
minimum at $64$ axes. The five-axis row of Table~\ref{tab:small}
shows how shared endpoints can still affect the minimum.

\section{Formal verification}\label{sec:lean}

The Lean project is named \href{https://github.com/ixixi/tensor-flattening-tests}{\texttt{tensor-flattening-tests}}.
We use Lean 4.35.0 and Mathlib
\href{https://github.com/leanprover-community/mathlib4/tree/56a005855ea17e0b0958f73ec801ae140b0a1679}{commit \texttt{56a005855ea1}}.
The namespace in Table~\ref{tab:lean} is \lean{TensorFlatteningTests}.
In \lean{test\_iff}, with finite axes $I$, columns indexed by $H$,
a field $K$, and $X:I\to H\to\mathrm{Bool}$, the statement is
\begin{quote}\small\ttfamily
(hd : $\forall$ i, 2 $\le$ n i) (h4 : 4 $\le$ Fintype.card I) :\\
($\forall$ T : Tensor K n, Pass X T $\to$ $\forall$ c, (flat T c).rank $\le$ 2) $\leftrightarrow$\\
\hspace*{1em}Four X $\land$ Triple n X
\end{quote}
Here \lean{Pass} imposes the \lean{Matrix.rank} bound on listed cuts,
\lean{Four} and \lean{Triple} express \eqref{eq:W} and \eqref{eq:T},
and \lean{locus\_iff} gives equality of the tensor sets. Finite checks
use kernel reduction. Running \texttt{checks/Verify.lean} prints types
and axiom dependencies. The only axioms reported are \texttt{propext},
\texttt{Classical.choice} and \texttt{Quot.sound}.

\clearpage
\begin{table}[!ht]
\centering
\small
\begin{tabular}{@{}ll@{}}
\toprule
Result & Lean declarations\\
\midrule
Theorem~\ref{thm:tensor} & \lean{test\_iff}, \lean{locus\_iff}\\
 & \lean{Sufficiency.detects\_iff\_four\_triple}\\
 & \lean{Sufficiency.detects\_iff\_hits}\\
Lemma~\ref{lem:quartets} & \lean{four\_iff\_quartets}, \lean{Four.crossing}\\
Theorem~\ref{thm:log} & \lean{minimum\_bounds}, \lean{minimum\_theta}\\
 & \lean{uniform\_logarithmic}, \lean{minimum\_mono}\\
Theorem~\ref{thm:count} & \lean{Sufficiency.detects\_fifteen}\\
 & \lean{Sufficiency.nonconstant\_fifteen}\\
 & \lean{Sufficiency.uniform\_fifteen}\\
 & \lean{Detects.lower}, \lean{hits\_fifteen}\\
Lemma~\ref{lem:flat} & \lean{detects\_iff}, \lean{rank\_padded}\\
 & \lean{rank\_of\_two\_products}, \lean{two\_terms}\\
Propositions~\ref{prop:pairs} and \ref{prop:triple} & \lean{bell\_exact}, \lean{triple\_exact}\\
Two and three axes & \lean{detects\_two}, \lean{detects\_three}\\
Theorem~\ref{thm:witness} & \lean{Detects.hits}, \lean{hits\_iff}\\
Lemma~\ref{lem:bound} & \lean{Four.project}, \lean{Detects.distance}\\
Lemma~\ref{lem:split} & \lean{Sufficiency.rank\_split}\\
Lemma~\ref{lem:active} & \lean{Sufficiency.rank\_active\_cut}\\
Lemma~\ref{lem:few} & \lean{Sufficiency.few\_active}\\
Lemma~\ref{lem:pivot} & \lean{Sufficiency.pivot\_exists}\\
Lemma~\ref{lem:propagation-pivot} & \lean{Sufficiency.propagate\_with\_contraction}\\
Proposition~\ref{prop:cross} & \lean{Sufficiency.cross\_rank}\\
Lemma~\ref{lem:closure} & \lean{Sufficiency.all\_cuts}\\
Proposition~\ref{prop:many} & \lean{Sufficiency.cross\_on\_active}\\
 & \lean{Sufficiency.many\_active}\\
 & \lean{Sufficiency.four\_active}\\
Lemma~\ref{lem:monotone} & \lean{lengths\_mono}, \lean{lengths\_eq}, \lean{lengths\_iff}\\
Lemma~\ref{lem:quarter} & \lean{quarter}, \lean{shrink}\\
Proposition~\ref{prop:parity} & \lean{greedy}, \lean{parity\_strong}, \lean{five\_bits}\\
Lemma~\ref{lem:anchors} & \lean{balanced\_short}, \lean{three\_anchors}\\
Proposition~\ref{prop:small} & \lean{small\_minimum}\\
Theorem~\ref{thm:max} & \lean{fifteen\_iff}, \lean{Four.max\_rows14}\\
Lemma~\ref{lem:condon} & \lean{simultaneous\_iff}\\
Proposition~\ref{prop:construction} & \lean{example\_strong}\\
Theorem~\ref{thm:distance} & \lean{distance\_max}, \lean{code16\_distance}, \lean{shortening}\\
 & \lean{short14\_profile}, \lean{code65\_distance}, \lean{short\_fail}\\
Lemma~\ref{lem:vote} & \lean{Four.majority}, \lean{Four.vote\_sum}\\
Propositions~\ref{prop:upper} and \ref{prop:lower} & \lean{Four.edge\_bound}, \lean{edge\_lower}\\
Propositions~\ref{prop:distribution} and \ref{prop:capacity} & \lean{distribution}, \lean{Four.impossible14}\\
Corollary~\ref{cor:essential} & \lean{Four.essential}, \lean{Four.irredundant}\\

\bottomrule
\end{tabular}
\caption{Selected declarations for the main arguments.}
\label{tab:lean}
\end{table}

\paragraph{Acknowledgments and AI assistance.}
The author thanks the contributors to Lean and Mathlib. OpenAI Codex
(GPT-6.3 Astra) developed the Lean proofs from the research notes, assisted in
revising the arguments and checking references, and prepared the English
manuscript and figures. AI-assisted review suggested the logarithmic
bounds, the comparison with shortened codes and changes to the exposition.

\end{document}